\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Finite sets of integral points over infinite algebraic extensions},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Finite sets of integral points\\over infinite algebraic extensions}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real algebraic extension
of the rationals with effective Northcott. Over the ring of
integers of every finite extension, we encode each distinct
output of a program by a nonempty finite set of integral
points, computable once the output appears. Existence is
undecidable even under a finiteness promise. The construction
uses a genus-four curve on a quadric. Of its two projections
of degree three, one supplies the intended cubic fields and
the other is controlled by an effective unit equation.
Mordell--Lang and Siegel give finitely many exceptional
extensions, which a search avoids without computing a bound.
We obtain a plane quintic and, in the totally real case, a
degree-eight equation in every arity at least three. A smooth
double cover adds local integral points and a bound at every
real point in degrees twelve and eighteen for three and four
unknowns, respectively.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\section{Introduction}

Can a computable algebraic field decide every single
quadratic equation but fail on a single plane cubic?
We ask for this distinction to survive after adjoining
arbitrarily many specified algebraic numbers, provided
that only finitely many are adjoined at once.

Ganz \cite[Theorem~5.2(3)]{Ganz103} constructs an algebraic
field with decidable root set and a complete decision problem
for systems of quadratics in three unknowns. One equation
is a different restriction. We exhibit a field on which
one equation first gives undecidability in degree three
and in two variables. This threshold is for points over
the field. We also give integral witnesses for all affirmative
instances of the reduction. The algorithm for quadratics
uses the field operations and local tests.

Checcoli and Widmer \cite{CW116} realise sequences of finite
solvable groups by Galois extensions whose compositum has
the Northcott property. We need this property effectively
together with control at each prime used by our reduction.
We arrange both through a separate ramified prime at each
step. A further congruence on its cubic polynomial stabilises
the part of each local degree divisible by two. This permits
the finite-layer quadratic tests of Koprowski and Czoga{\l}a
\cite{Quad51} even on the normal closure.

The dependence on the input is computable. We produce a
prime, without claiming a polynomial expression for that
prime in the input. The ambient fields are infinite. For
comparison, the few-variable question over the ordinary
integers in Sun and Xie \cite{SX} keeps the ring fixed
and asks for polynomial dependence in a representation.
Our construction does not answer the three- or four-variable
question over the ordinary integers.

The main point of this paper is the difference between a
minimal field and an actual solution. One field may already
support infinitely many solutions. Section~\ref{sec:cubic116}
gives the cubic threshold and the height calculation used
below. Section~\ref{sec:field117} constructs a second tower
in which entire finite sets of integral points can be kept
unchanged at all later stages. Faltings' theorem
\cite{Faltings101} and Siegel's theorem, as stated in
\cite[\S1]{ABP}, control triples of conjugates. The effective
unit estimates of Gy\H ory and Yu~\cite{GY36} make the tests
at each finite layer terminate. Neither construction assumes
an effective form of Mordell's conjecture.
Corollary~\ref{cor:escape117} allows a prescribed computable
height search and a prescribed sound negative test to fail
throughout the reduction. The two towers are chosen separately. In the second one
we do not claim an algorithm for arbitrary quadratic
equations over the ring of integers.
\section[Sharp thresholds over two infinite fields]{A sharp cubic threshold over two infinite fields and all their finite extensions}
\label{sec:cubic116}

This construction uses no conjecture, height inequality of
\(abc\) type or Diophantine compiler. We count minimal fields
over which a point exists. We do not identify this count with
the number of points. In return we obtain smooth plane cubics
and the same decision threshold over all finite extensions
of the constructed fields.

\begin{theorem}\label{th:cubic116}
There is a computable infinite totally real field \(L\)
algebraic over \(\Q\), with normal closure \(M\), such that
\[
 \operatorname{Gal}(M/\Q)\simeq\prod_{n\ge1} S_3,\qquad
 [D:\Q]\text{ is a power of three for every finite }D\subset L .
\]
For \(B=L\) or \(M\) and every number field \(E\), put \(K=EB\).
The following conclusions hold uniformly given \(E\).
\begin{enumerate}
\item Membership in \(K\) is decidable in an effective copy of
\(\overline{\Q}\). The elements of any bounded absolute
Weil height can be listed effectively. The existence of a zero
in \(K\) is decidable for univariate polynomials of arbitrary
degree and for a single polynomial of degree at most two in
any number of variables, with coefficients in \(K\).
\item For every \(2\le m\le8\), existence of a zero over \(K\)
is many-one complete among computably enumerable problems,
already for one integer-coefficient cubic in \(m\) variables
with smooth geometrically integral projective closure.
The constructed instances give the same answers for affine
points over \(K\), integral points over \(\mathcal O_K\),
points over every intermediate ring \(\mathcal O_K\subseteq
R\subseteq K\), and projective points over \(K\).
\item There is a binary cubic \(F=F_E\) such that in arities
two, three and four one may use respectively
\begin{equation}\label{eq:family116}
 \begin{aligned}
 F(X,Y)&=p,\\
 F(X,Y)&=pF(1,Z),\\
 F(X,Y)&=pF(1,Z)+p^2 W^3 .
 \end{aligned}
\end{equation}
Only the rational prime \(p\) varies. For \(E=\Q\) one can take
\[
                        F(X,Y)=X^3-3XY^2+Y^3 .
\]
At a positive instance of the reduction an integral point
already exists over a cubic field in \(L\). At a negative
instance there is a local obstruction even over \(EM\).
\end{enumerate}
\end{theorem}

The range in (ii) includes each of three and four variables
separately. These are equations over infinite extensions.
Their coefficients are ordinary integers, but their successful
witnesses need not be ordinary integers. Every finite extension
of \(B\) is \(EB\) for a suitable number field \(E\), by taking
the field generated over \(\Q\) by finitely many generators.

Call a number field \(D\subseteq L\) minimal for an equation
if the equation has a \(D\)-point and no point over a proper
subfield of \(D\). Write \(W_j(e)\) for the set of distinct
nonnegative outputs of program \(j\) on integer input \(e\),
using an effective universal enumeration.

\begin{theorem}\label{th:minimal116}
For every number field \(E\) one can compute \(p=p(E,j,e)\)
so that in every arity in Theorem~\ref{th:cubic116} the number
of minimal fields between \(E\) and \(EL\), with minimality
taken over \(E\), equals \(\# W_j(e)\). They all have
relative degree three and their normal closures over \(E\)
are linearly disjoint. Inside \(EM\) the number of actual
relative cubic fields with a point is \(3\# W_j(e)\),
in exactly \(\# W_j(e)\) isomorphism classes over \(E\). These counts are the same
for affine, integral and projective points. In particular
undecidability persists on the promise of at most one minimal
field inside \(EL\) relative to \(E\).
\end{theorem}

\subsection{A prime for each input}

Index the positive integers \(i\) computably by triples
\((E,j,e)\) with a presentation of a number field \(E\).
Allow repeated presentations of isomorphic fields. Include a
distinguished presentation of \(\Q\) computably in the list.
We reserve label zero for a request that carries no data.
For a given \(E\) fix a cyclic cubic field \(C_E\) as follows.
For the distinguished \(\Q\) take the maximal real subfield
of \(\Q(\zeta_9)\). Otherwise choose a prime \(r\equiv7\bmod12\)
unramified in the normal closure of \(E\) and take the unique
cubic subfield of \(\Q(\zeta_r)\). Such primes exist by
Dirichlet's theorem. Choose an integral generator of trace
zero, replacing a generator \(\gamma\) by
\(3\gamma-\operatorname{Tr}(\gamma)\) if necessary. Write
its minimal polynomial and binary form as
\[
 f(T)=T^3+A T+B_0,\qquad
 F_E(X,Y)=X^3+A XY^2+B_0Y^3,\qquad
 \Delta=-4A^3-27B_0^2>0 .
\]
In particular \(A<0,\ B_0\ne0\). For \(\Q\) the generator
\(\zeta_9+\zeta_9^{-1}\) gives the form in the theorem.
Use this choice also at label zero.

At stage \(n\ge1\) we will choose a new prime \(p_n\) and
then adjoin one real cubic generator, of label \(i\le n\).
Use \(p_0\) chosen by the same rule initially. Let \(M_{n-1}\)
be the compositum of the splitting fields already adjoined,
with \(M_0=\Q\). For the label \(n\), let \(E^c\) denote the
normal closure of its specified field. Choose \(p_n\) larger
than all earlier primes in the sequence, prime to \(6\Delta\)
for this form, such that
\begin{equation}\label{eq:primes116}
 \begin{gathered}
 p_n\equiv1\bmod 12\prod_{a<n}p_a,\qquad
 p_n\text{ splits completely in } E^c M_{n-1},\\
 X^3-p_a\text{ splits completely modulo }p_n\quad(a<n),\\
 f\bmod p_n\text{ is irreducible}.
 \end{gathered}
\end{equation}
For \(n=0\) take empty products and the trivial previous field.

Here is the disjointness needed for this choice. Let \(D\)
be \(E^c\) times the cyclotomic field of conductor
\(12\prod_{a<n}p_a\). It does not contain \(C_E\). In the
case of conductor \(r\), \(D\) is unramified at \(r\), since
the preceding primes are one modulo twelve. In the distinguished
case its ramification index at three divides two. In either
case \(C_E\) is totally ramified at the indicated prime.
Let \(D'\) be obtained from \(D\) by adjoining the earlier
splitting fields and the splitting fields of \(X^3-p_a\).
Each of these additional fields has group \(S_3\), as will
be verified inductively for the earlier fields.

Every cyclic cubic subextension of \(D'/\Q\) lies in \(D\).
Indeed put \(G=\operatorname{Gal}(D'/\Q)\) and
\(H=\operatorname{Gal}(D'/D)\). The group \(H\) embeds
in a product of copies of \(S_3\) by restriction.
Let \(V\subset H\) be the kernel of all the corresponding
signs. It is a vector subspace of a product of copies of
\(\mathbb F_3\). Conjugation on \(V\) factors through the
image of \(G\) under these signs, a group of order a power
of two. Each coordinate sign is nontrivial on this image
by surjectivity onto the corresponding \(S_3\). The sum of
the translates of any vector over the sign image is therefore
zero coordinate by coordinate. A homomorphism from \(G\) to
a group of order three kills \(V\) by this sum, and kills
\(H/V\) by its order. This proves the assertion.
Consequently \(D'\cap C_E=\Q\), and Chebotarev
\cite{Cheb51} gives \eqref{eq:primes116} by taking the
identity on \(D'\) and a nonidentity on \(C_E\). Search
using finite splitting tests suffices.

\subsection{A cubic field for each distinct output}

At stage \(n\) simulate finitely many steps of the programs at
labels \(1,\ldots,n\). Increase the simulation times without
bound for each label. Queue every new pair of a label and a
distinct output, only once. Serve one request in order of
arrival, breaking ties computably. If there is none, use
label zero. This serves every actual request eventually and
keeps the stages computable even during an arbitrarily long
wait.

For the label \(i\) served at this stage use its fixed \(A,B_0\)
and adjoin the largest real root \(\alpha_n\) of
\[
       G_n(X)=F_E(X,t)-p_i=X^3+A t^2 X+B_0t^3-p_i .
\]
Require a positive integer \(t=t_n\) divisible by
\( 6^4 (n!)^4\prod_{a=0}^{n}p_a\). Take \(t\) large enough
that all roots are real and distinct. The discriminant
\[
             D_i(t)=-4A^3t^6-27(B_0t^3-p_i)^2
\]
has positive leading coefficient and is squarefree as a
polynomial over \(\Q\). Indeed as a quadratic in \(t^3\)
it has nonzero constant term and discriminant
\(-432A^3p_i^2\ne0\).
Choose a prime \(q_n>2^{120n}\) unramified in \(M_{n-1}\),
unramified also in the number fields specified by the first
\(n\) positive labels, avoiding the step and the finitely many exceptional primes
of this polynomial, such that \(D_i\) has a simple root
modulo \(q_n\). There are infinitely many prime divisors of
the values of a nonconstant integer polynomial. To recall
the argument, if all such primes divided \(b\), take a
nonzero value \(c=D_i(u)\). Then \(D_i(u+bcz)/c\) is a
nonconstant integral polynomial congruent to one modulo
\(b\), a contradiction for large \(z\). Avoiding the
discriminant gives a simple root. Keep the required
divisibilities of \(t\) and choose one lift of the root
modulo \(q_n^2\) for which \(q_n\Vert D_i(t)\). The Chinese
remainder theorem leaves arbitrarily large such \(t\).

The cubic is Eisenstein at \(p_i\). Its discriminant has
odd valuation at \(q_n\), so its splitting field \(S_n\)
has group \(S_3\) with inertia a transposition there.
Its only quadratic subfield is ramified at this prime.
Every nontrivial normal subextension contains that quadratic
field. Thus \(S_n\) is linearly disjoint from \(M_{n-1}\).
Set
\[
 L_n=\Q(\alpha_1,\ldots,\alpha_n),\qquad
 M_n=M_{n-1}S_n,\qquad L=\bigcup_n L_n,\qquad M=\bigcup_n M_n .
\]
Induction gives the claimed product group, and
\([L_n:\Q]=3^n\). The normal closure of \(L\) is \(M\).

An essential consequence of the prime conditions is
\begin{equation}\label{eq:separation116}
 p_a\text{ splits completely in } S_n
                  \quad\text{whenever }a\ne i .
\end{equation}
If \(a>n\) this is required when \(p_a\) is chosen.
Otherwise \(G_n\bmod p_a\) is \(X^3-p_i\). When \(a<i\)
use \(p_i\equiv1\bmod p_a\) and \(p_a\equiv1\bmod3\).
When \(i<a\le n\) use the prescribed splitting of
\(X^3-p_i\). The three roots are distinct in both cases.

\subsection{Recognising elements and deciding all quadratics}

Fix \(E\) independently of the label being served. For all
\(n\) beyond a computable bound depending on the discriminant
of \(E\), \(q_n\) is unramified in \(D=EM_{n-1}\).
Thus \(\operatorname{Gal}(DS_n/D)=S_3\) by the same quadratic
subfield argument. If \(\alpha\in DS_n\setminus D\) and
\(d=[D(\alpha):D]\), then
\begin{equation}\label{eq:height116}
                 q_n\le 2^{d(d-1)} H(\alpha)^{2d(d-1)},
                      \qquad 2\le d\le6 ,
\end{equation}
where \(H\) is absolute multiplicative height.
Indeed at every place of \(D\) above \(q_n\) inertia in
\(DS_n/D\) is generated by a transposition. It cannot act
trivially on all the embeddings of \(D(\alpha)/D\), since
its conjugates generate \(S_3\). Thus every such place
divides the relative discriminant, whose absolute norm is
at least \(q_n^{[D:\Q]}\).

For completeness put \(T=D(\alpha)\) and let \(\mathfrak b\)
be the denominator ideal of \(\alpha\) there. The lattice
generated over \(\mathcal O_D\) by \(1,\alpha,\ldots,\alpha^{d-1}\)
lies in \(\mathfrak b^{-(d-1)}\). Comparing local determinants
bounds the norm of the relative discriminant of \(T/D\)
by the absolute norm of the discriminant of this power basis
times \((\mathrm N\mathfrak b)^{2(d-1)}\).
For conjugates \(x,y\) at any embedding use
\(|x-y|\le2\max(1,|x|)\max(1,|y|)\) in the Vandermonde product.
The resulting archimedean factors and the denominator norm
give the right side of \eqref{eq:height116} raised to
\([D:\Q]\). This proves the bound.

Since \(q_n>2^{120n}\), elements of \(EM\) of height at most
any given \(B_1\ge1\) all lie in \(EM_b\) for a computable
\(b\). Enlarge \(b\) to cover the exceptional primes for \(E\).
Then
\[
                   EL\cap EM_b=EL_b .
\]
Indeed each subsequent \(S_n\) is disjoint from \(EM_{n-1}\).
For any finite number of these steps the chosen cubic fields
have joint degree \(3^k\) over \(EM_b\) for \(k\) steps, hence
also over \(EL_b\), proving the equality by linear disjointness.
This gives both membership tests by bounding the height of
the proposed element from above. To list all elements of height
at most \(B_1\), enumerate primitive minimal polynomials of
degree \(a\le[EM_b:\Q]\) and coefficients at most \(2^aB_1^a\)
in absolute value, then filter their roots by height and
membership. This bound follows by expanding the product over
the conjugates. Rational multiplicative height bounds suffice
and allow exact comparison. The field algorithms also decide
the existence of a root of any univariate polynomial by testing
the algebraic roots, treating the zero polynomial separately.

We next show that the quadratic problem does not acquire
a new undecidable family on passing from \(L\) to \(M\).
For each rational prime \(p\) and every stage \(n\ge p\),
the discriminant \(D_i(t_n)\) has square class \(-3\)
in \(\Q_p\). For \(p\ne p_i\), divide by
\(-27p_i^2\) and use \(t_n\equiv0\bmod p\).
The ratio is one modulo \(p\) at odd primes and one
modulo eight at two, using the factor \(6^4\) for two and
three. At \(p=p_i>3\) the same ratio is one modulo \(p\)
because \(p\mid t_n\). Hence in each local splitting field
the only possible quadratic resolvent is \(\Q_p(\sqrt{-3})\),
and this field is contained there even when trivial.
After stage \(p\) each further local degree over \(p\) in
\(EM_n/EM_{n-1}\) divides three. Indeed adjoining the roots
after the discriminant has become a square has Galois group
contained in \(A_3\). All the cubic splitting fields are
totally real, so real places cannot disappear.

Here are details of the decision algorithm. Put the
coefficients in a finite layer and split off the radical of
the quadratic part by linear algebra. A nonzero linear term
on the radical gives a solution immediately. Otherwise complete
the square, treating constants and a zero target directly.
For a nondegenerate form \(Q\) and a nonzero target \(c\),
the problem is isotropy of \(Q-cZ^2\). An isotropic vector
with \(Z=0\) gives a hyperbolic plane in \(Q\), which already
represents \(c\).

An anisotropic quadratic form stays anisotropic under odd
degree extensions. Indeed if it first becomes isotropic
over a simple extension of smallest odd degree \(u>1\),
represent a nonzero isotropic vector by coordinate polynomials
of degrees less than \(u\), dividing out their common factor.
Evaluation gives a nonzero polynomial of even degree at most
\(2u-2\) by anisotropy of the leading vector. Dividing by
the minimal polynomial leaves a polynomial of positive odd
degree less than \(u\). An irreducible factor of odd degree
gives a smaller counterexample, since the coordinates are
coprime. In \(EL\) this suffices once the coefficients lie
in a layer \(EL_b\) past the disjointness cutoff, since each
later degree is three. Use the number field test there
\cite{Quad51}.

For \(EM\), a binary homogeneous test reduces to a univariate
square test, and ranks below two are immediate. For rank at
least three, diagonalise at the coefficient layer. Only the
archimedean places, places over two, and places where a
diagonal coefficient is not a unit need checking. Elsewhere a
nondegenerate form of rank at least three over a finite field
of odd characteristic has a nontrivial zero, which lifts.
Advance to a layer of index at least every rational prime on
this finite list. Check isotropy over that number field.
If it fails, a local failure exists by Hasse--Minkowski.
It must be over one of the listed places. It persists by the
odd local degrees just proved, or by persistence of a real
place. Conversely a solution persists in the union. This
proves part (i) of Theorem~\ref{th:cubic116}.

\subsection{Smooth cubics and the minimal fields}

Fix a label \(i\) for \((E,j,e)\), write \(p=p_i\) and
\(F=F_E\). Define forms in one, two and three variables by
\[
 \begin{aligned}
 H_1(X)&=X^3,\qquad H_2(X,Y)=F(X,Y),\\
 H_3(X,Y,Z)&=
 \mathrm N_{C_E/\Q}(X+\theta Y+\theta^2 Z)+p Z^3 ,
 \end{aligned}
\]
where \(-\theta\) is the chosen generator with minimal
polynomial \(f\). In particular \(H_3(X,Y,0)=H_2(X,Y)\).
At \(p\) the reduction of each form vanishes only at the
origin over \(\mathbb F_p\), by irreducibility of \(f\)
and the field norm. On a nonzero vector of \(p\)-adic
arguments the valuation of \(H_d\) therefore equals three
times the least coordinate valuation.

Over characteristic zero the three gradients vanish only
at the origin. This is immediate in one variable and follows
from separability in two. For the third assertion change
coordinates to \(U_a=X+\theta_aY+\theta_a^2 Z\) for the
three conjugates of \(\theta\). Interpolation gives
\(Z=\sum c_a U_a\), with
\(c_a=\prod_{b\ne a}(\theta_a-\theta_b)^{-1}\) and
\(\prod c_a=-1/\Delta\). In coordinates \(V_a=c_aU_a\)
the form is proportional to
\[
 V_1V_2V_3-(p/\Delta)(V_1+V_2+V_3)^3 .
\]
If the sum is zero, vanishing of the gradient forces all
pairwise products to be zero, whence all coordinates vanish.
Otherwise the three products must be nonzero and equal.
Thus all \(V_a\) coincide, which would require
\(\Delta=27p\). This contradicts \(p\nmid\Delta\).

For \(m=2,\ldots,8\), choose the block sizes respectively as
\[
 (2,1),\ (2,2),\ (2,2,1),\ (2,2,2),\
                (3,2,2),\ (3,3,2),\ (3,3,3).
\]
Use disjoint blocks in the form
\begin{equation}\label{eq:block116}
       H_{d_1}(\mathbf X)-pH_{d_2}(\mathbf Y)
                                -p^2 H_{d_3}(\mathbf Z),
\end{equation}
omitting the last term in the two-block case. Put the first
coordinate of \(\mathbf Y\) equal to one. This gives
\eqref{eq:family116} in the three indicated arities. Each
projective closure is smooth by the gradient check. It is
geometrically integral since distinct positive-degree factors
of a hypersurface in \(\mathbb P^m\), \(m\ge2\), would meet
and give a singular point, and repeated factors are excluded
as well.

Suppose \(W_j(e)\) is empty. Then all \(S_n\) split completely
at \(p\) by \eqref{eq:separation116}, and \(E\) does too by
\eqref{eq:primes116}. At a place above \(p\) the completion
of \(EM\) is \(\Q_p\), since the finite composita embed
compatibly there. The nonzero terms in \eqref{eq:block116}
have pairwise distinct valuations modulo three. Their sum
cannot vanish unless the vector is zero. In contrast, if an
output at this label is served at stage \(n\), take the first
two coordinates of \(\mathbf X\) equal to \(\alpha_n,t_n\),
the first coordinate of \(\mathbf Y\) equal to one, and all
remaining coordinates zero. This is an integral point over
\(\Q(\alpha_n)\) by the defining cubic. A program with one
output on halting and none otherwise proves the claimed
hardness. The polynomials are computable before any information
on halting is required, since the construction through label
\(i\) uses only finite simulations. Enumeration of algebraic
tuples using the membership test proves the upper bound.
This proves Theorem~\ref{th:cubic116}.

\begin{proof}[Proof of Theorem~\ref{th:minimal116}]
Fix the label \(i\ge1\) of \((E,j,e)\). For every \(n\ge i\)
the new prime \(q_n\) is unramified in \(EM_{n-1}\) by its
choice. Thus for every \(b\ge i\)
\[
 \operatorname{Gal}(EM_b/E)=
 \operatorname{Gal}(EM_{i-1}/E)\times\prod_{i\le n\le b}S_3 .
\]
The early field \(EM_{i-1}\) splits completely at \(p_i\),
as do all subsequent factors with other labels.

The subgroup fixing a field between \(E\) and \(EL_b\)
contains the individual point stabilisers in the later
factors. If its projection to such a factor exceeds the
stabiliser, conjugation of the individual transposition
produces a different transposition supported on that factor.
It then contains the entire factor. Otherwise the field
contains \(E(\alpha_n)\) for this factor. Therefore if a
finite intermediate field contains none of the chosen cubic
extensions for the specified label, it is contained in the
compositum of the early field and factors with other labels.
The local argument precludes a point. Each matching
\(E(\alpha_n)\) by itself supplies an integral point.
This proves the assertion about minimal fields.

A relative cubic subfield of \(EM_b\) gives a transitive
action of this product on three embeddings. If all later
factors act trivially it is contained in the early field
and cannot supply a point. Otherwise a later \(S_3\) has
nontrivial normal image in the transitive group. The image
cannot be of order three by abelianisation or of order two
by normality, so it is \(S_3\). All other factors commute
with it and therefore act trivially. Each matching factor
contributes exactly the three conjugate cubic fields.
Their normal closures for different factors are disjoint,
excluding further isomorphisms. Finally use a program with
at most one output, printed if and only if it halts.
\end{proof}

\begin{corollary}\label{cor:quad116}
For every field \(K\) of Theorem~\ref{th:cubic116}, solubility
of a system of three quadratic equations in four variables
over \(K\) is undecidable, even for smooth geometrically integral
affine curves for which any two of the three equations already
have a common ordinary integer point.
\end{corollary}
\begin{proof}
Use
\[
          U=X^2,\qquad V=Y^2,\qquad
           XU+AXV+B_0YV+(1-A)(V-Y^2)=p .
\]
Eliminating \(U,V\) gives an isomorphism with the affine
plane cubic in \eqref{eq:family116}. For the first two
conditions take all coordinates zero. For the second and
third take \(X=1,Y=V=0,U=p\). For the first and third
take \(X=U=1,Y=0,V=p-1\).
\end{proof}

\paragraph{A check of the local conditions.}
For the displayed rational form, take the two primes \(13,3121\)
and put \(t=6^4\cdot13\cdot3121\). In either order, the
cubic at the first prime splits at the other prime. The
discriminants for the two choices of the first prime have
simple prime divisors \(7\) and \(5\), respectively.
The script \path{verification116/cubic116.py} also checks the
norm on the \(2196\) nonzero vectors over \(\mathbb F_{13}\).
We have imposed no growth bound on the auxiliary primes in
this finite test. The existence argument for the infinite
sequence is independent of it.

\section[Finite sets of points over all finite extensions]{Counting actual integral points over every finite extension of an odd-degree tower}
\label{sec:field117}

A single cubic field can supply infinitely many points on
a cubic hypersurface. Thus a finite number of minimal fields
in Theorem~\ref{th:minimal116} does not by itself imply
finiteness of the set of solutions. We obtain both controls
by changing the curve. The proof uses the Mordell--Lang
theorem and effective unit equations. It does not use an
\(abc\) inequality.

Write \(W_j(e)\) for the distinct outputs of the program
as in Section~\ref{sec:cubic116}. For a prime \(a>13\) put
\begin{equation}\label{eq:form117f}
 G_a(T,Z)=Z^3-(Z+1)(2Z+1)(T^3+a).
\end{equation}
For \(m\ge2\) start with \(U_1=X_1\) and put
\(U_l=U_{l-1}^5+aX_l^5\) for \(2\le l<m\).
Use the polynomial \(G_a(U_{m-1},Z)\).
When the ground field is totally real we allow a second
choice, with \(T=\sum_{l=1}^{m-1}X_l^2\) in \eqref{eq:form117f}.

\begin{theorem}\label{th:field117}
There exists a computable infinite totally real extension
\(L/\Q\) whose finite subfields have degree a power of three.
For every number field \(E\), put \(K=EL\).
Membership in \(K\) and in \(\mathcal O_K\) is decidable and
\(K\) has effective Northcott, uniformly in \(E\).

For each \(E,m,j,e\) and choice of formula as above one can
compute a prime \(a\) such that the resulting hypersurface
has the following properties.
\begin{enumerate}
\item Its integral points over \(\mathcal O_K\) are in
bijection with a disjoint union of nonempty finite sets,
one set per distinct output in \(W_j(e)\). On seeing an
output one can compute the entire corresponding set, with
a terminating algorithm. Thus the actual point set is empty
or finite exactly when the output set is empty or finite,
respectively.
\item The minimal finite intermediate fields over \(E\)
supporting an integral point number exactly \(\#W_j(e)\).
They are cubic over \(E\), with linearly disjoint normal
closures of group \(S_3\) over \(E\).
\item The affine hypersurface is smooth and geometrically
integral. The total degree is \(2+3\cdot5^{m-2}\) for the
first formula and eight for the second. When there are
infinitely many outputs, one can choose one point per output
so that every infinite subset of the chosen points is
Zariski dense.
\end{enumerate}
\end{theorem}

This includes all finite extensions of \(L\), since any
such extension is generated by finitely many algebraic
numbers. In particular a single family of degree eight in
three or four variables works over the integer rings of
all totally real finite extensions of \(L\).
Even the promise of a finite solution set and at most
one minimal field leaves existence undecidable. The
sizes of the finite sets in (i) need not be one.
The parameter \(a\) is selected computably and the
ground field \(L\) is part of the construction.

\subsection{Integral points of relative degree three}

We first give the finiteness argument needed to reject
undesired extensions in a search. A point of an affine
curve over a number field is called integral here if
its specified affine coordinates are algebraic integers.

\begin{lemma}\label{lem:triples117f}
Let \(C\) be a smooth projective geometrically integral
curve of genus at least four over a number field \(B\),
and fix an affine open with affine coordinates. Only
finitely many integral points of degree three over \(B\)
have a sum \(D\) of their three conjugates with
\(h^0(C_{\overline B},\mathcal O(D))=1\).
\end{lemma}
\begin{proof}
Pass to a fixed finite extension if needed to translate
\(\operatorname{Pic}^3 C\) to the Jacobian \(J\), keeping
the same triples of \(B\)-conjugates. Write
\(\pi:C^{(3)}\to W_3\subset J\) for the Abel map.
On the locus in question the complete linear system
consists of just \(D\), so the fibre is a point.
For a reduced divisor \(P_1+P_2+P_3\), the image of
the differential is spanned by the three evaluations
of regular differentials at the \(P_i\), viewed as
vectors in \(T_0J=H^0(C,\Omega^1)^*\) after choices
of local parameters. This follows by differentiating
the three Abel integrals separately over \(\mathbb C\).
The vectors are independent here by Riemann--Roch.

By Faltings' Mordell--Lang theorem~\cite{Faltings101}
the closure of the images of our triples is a finite
union of translates of abelian subvarieties. Work with
an irreducible component \(A+c\) of positive dimension
\(r\). It is covered densely by the indicated images.
Above its general point the fibre is a single reduced
triple with \(h^0=1\), since the complementary conditions
are closed under the proper Abel map. There is consequently
a unique dominating component of its inverse image and
a rational inverse there, by generic degree one in
characteristic zero.

Suppose \(r\ge2\). Since \(r\le3<\dim J\), the annihilator
\(V\) of \(T_0A\) in \(H^0(C,\Omega^1)\) is nonzero.
The case
\(r=3\) is impossible: then \(W_3=A+c\), whereas differences
of elements of \(W_3\) contain \(C-C\), which generates
\(J\). Thus \(r=2\) and \(\dim V\ge2\).
The differential of the rational inverse at general points
shows that \(T_0A\) lies in the span of the three evaluations.
Their restrictions to \(V\) therefore span at most a line.
The linear system \(V\), after removal of its fixed divisor,
defines a nonconstant map from \(C\) to a projective space.
Except for the finitely many base points, the three points
must all have the same image. Such triples form a family
of dimension at most one because the map has finite fibres.
Allowing some members of the triple to be fixed base points
does not increase this bound. This contradicts \(r=2\).

For \(r=1\) use the rational inverse to pull symmetric
polynomials in the affine coordinates back to the elliptic
translate. Some such polynomial with rational coefficients
is nonconstant there. Indeed the coefficients of the product
of the three linear polynomials
\(V_0+\sum_{\nu}V_\nu x_\nu(P_i)\) in independent variables
\(V_\nu\) determine the unordered triple by factorisation.
At the indicated triples these coefficients are integral.
Pass to a number field defining the translate and the
rational inverse. A nonconstant coefficient is a rational
function on a smooth projective curve of genus one and has
a pole. Siegel's theorem~\cite[\S1]{ABP} gives only finitely
many points with integral value outside its poles. For
clarity, the function defines a finite morphism to the
projective line. The coordinate ring above the affine
line is finite over the polynomial ring in this function,
so integral values give integral affine coordinates after
inverting a fixed finite set of primes. This justifies
the application of Siegel's theorem. The finitely many
points excluded from the rational inverse add only finitely
many triples with \(h^0=1\). This excludes all positive
dimensional components and proves the lemma.
\end{proof}

\begin{lemma}\label{lem:curves117f}
Over any number field \(B\) one can effectively list the
integral points on the following affine curves:
\[
  C_a:\ G_a(T,Z)=0,\qquad
  V_{a,h}:\ X^5+aY^5=h\quad (h\in B^\times).
\]
Only finitely many cubic extensions of \(B\) inside a fixed
algebraic closure add an integral point of \(V_{a,h}\).
Only finitely many add an integral point of \(C_a\) with
\(T\notin B\).
\end{lemma}
\begin{proof}
On \(C_a\) each of \(Z+1,2Z+1\) is a unit, since it
divides \(Z^3\) and is coprime to \(Z\). The effective
two-variable unit equation
\(2(Z+1)-(2Z+1)=1\) gives a finite list for \(Z\) by
Gy\H ory and Yu~\cite[Theorem~1]{GY36}. Solve for \(T\)
and keep the integral roots in \(B\). For \(V_{a,h}\)
split the binary form over a finite extension and apply
the same unit bound to three distinct linear factors.
Indeed one can invert finitely many primes so that
the factors evaluated on any integral solution are units,
as their product is a fixed nonzero element. Invert also
the primes of the three nonzero coefficients of their
linear dependence. Divide this dependence by one term
to obtain a two-variable unit equation. The ratios determine
the direction and the fifth power fixes the scale up
to a finite choice.

Write the equation of \(C_a\) as
\[
       T^3=\frac{Z^3-a(Z+1)(2Z+1)}{(Z+1)(2Z+1)} .
\]
The numerator has discriminant \(a^2(4a^2-27)\ne0\).
There are three simple zeros and three simple poles,
including the pole at infinity. Thus the curve is
geometrically integral. Its closure in
\(\mathbb P^1_T\times\mathbb P^1_Z\) is smooth of bidegree
\((3,3)\). Away from zeros and poles one can differentiate
in \(T\), and at each zero or pole the indicated rational
function or its reciprocal is a local parameter. By adjunction
the genus is four and the canonical bundle is the restriction
of \(\mathcal O(1,1)\). Its four independent sections give
the Segre embedding on the curve.

Here there are two degree-three projections, and both
must be considered. For a reduced triple with \(h^0(D)>1\),
Riemann--Roch gives \(h^0(K_C-D)=h^0(D)\ge2\).
At least two independent hyperplanes contain the three
canonical points. Their common line lies on the Segre
quadric, since it meets it in three distinct points.
A line on the quadric is a fibre of one of its two
projections, as its two nonnegative projection degrees sum
to one. Thus three conjugates have either a common \(T\)
or a common \(Z\). In the first case \(T\in B\).
In the second, \(Z\in B\), so the unit equation above
leaves only finitely many choices, each giving at most
three values of \(T\). All remaining triples fall under
Lemma~\ref{lem:triples117f}.

The completion of \(V_{a,h}\) is a smooth plane quintic
of genus six. Its canonical system consists of conics.
Three distinct points impose independent conditions on
conics, since a product of two lines through two of them
can avoid the third. Riemann--Roch therefore gives
\(h^0=1\) for every reduced triple. Now apply
Lemma~\ref{lem:triples117f} in both cases. A genuinely
new point of a cubic extension generates that extension,
which proves the assertions.
\end{proof}

\subsection{The labels and the order of the choices}

Enumerate all labels \(i=(E_i,m_i,j_i,e_i,\eta_i)\)
computably, with the positive integer position also denoted
by \(i\). The last entry specifies the fifth-power formula
or, for totally real \(E_i\), the square-sum formula.
Use embedded number fields and let a superscript \(c\)
denote normal closure over \(\Q\).
Start with \(L_0=M_0=\Q\). At stage \(n\), \(M_{n-1}\)
is the normal closure of \(L_{n-1}\).
Choose a new prime \(a_n>13\) unramified in
\(E_n^c M_{n-1}\), distinct from all earlier labels'
primes and all earlier auxiliary discriminant primes.
Choose it large enough that \(C_{a_n}\) has no integral
point over \(B_n=E_n L_{n-1}\).
Indeed the list for \(Z\) in Lemma~\ref{lem:curves117f}
is independent of \(a_n\). For each value of \(Z\) it
remains to avoid
\[
                \frac{Z^3}{(Z+1)(2Z+1)}-a_n=T^3
                     \qquad(T\in\mathcal O_{B_n}).
\]
Here the fraction is an algebraic integer. For each such
fraction \(v\), choose a distinct auxiliary prime \(l>13\)
splitting completely in \(B_n^c(\zeta_3)\) and avoiding the finite
exceptional set, and one place over it. Require \(a_n\)
to have a nonzero residue there such that \(v-a_n\) is
a noncube modulo \(l\), since \(l\equiv1\bmod3\). This is possible even if \(v\)
reduces to zero. Dirichlet's theorem and the Chinese
remainder theorem give the required prime \(a_n\).
This local choice handles fields with no real place.

For the first \(n\) labels simulate the programs for
\(n\) steps. Queue each newly seen pair of label and
output exactly once. Serve one pair in order of arrival
with computable tie breaking. If the queue is empty,
leave both fields unchanged. There are infinitely many
served pairs and every queued pair is served eventually.

Suppose the current label is \(i\le n\).
Write \(H=5^{m_i-2}\) for the first formula and \(H=2\)
for the second. For each other active label \(l\le n\)
we need a separate prime \(q_l\) splitting completely in
\begin{equation}\label{eq:split117f}
        E_l^c M_{n-1}\,\operatorname{Spl}(X^{3H}+a_i)\,\Q(\zeta_3)
\end{equation}
and with \(-a_l\) a noncube modulo \(q_l\). Here \(\zeta_3\) is a primitive
cube root of unity. The operator
\(\operatorname{Spl}\) denotes the splitting field over
\(\Q\). Require the primes to be distinct, larger than
\(13\), and prime to \(3H a_i\) and every active \(a_l\).

Here is the disjointness argument. Every earlier extension
stage \(s\) added to \(M_{s-1}\) a splitting field with
group \(S_3\) and a private prime \(r_s\) ramifying in its
quadratic subfield. By construction below \(r_s\) was
unramified in the preceding normal closure and in all
\(E_b^c\) for \(b\le s\), and unequal to any label prime
then or later. At stage \(l\) the field
\[
          E_l^c M_{l-1}\,\operatorname{Spl}(X^{3H}+a_i)\,\Q(\zeta_3)
\]
is unramified at \(a_l\), since \(i\ne l\) and \(H\)
has prime divisors only among \(2,5\). Call this field \(D_l\). Adjoining a cube root
of \(-a_l\) gives a cyclic extension of degree three over
\(D_l\), by the valuation at \(a_l\) and the presence of
\(\zeta_3\). Adjoin instead the accepted splitting fields
from stages \(l\le s<n\) in order. At each step \(r_s\)
is unramified in the compositum already formed, including
the binomial splitting field, as \(r_s>13\) and \(r_s\ne a_i\).
The new \(S_3\)-field is disjoint from this compositum
because every nontrivial normal subextension contains
its quadratic subfield ramified at \(r_s\). The Galois
group of \eqref{eq:split117f} over \(D_l\) is therefore
a product of copies of \(S_3\). It has no cyclic quotient
of order three. The cube root is still missing.
Use Chebotarev~\cite{Cheb51} in the compositum with the
splitting field of \(X^3+a_l\), prescribing trivial
restriction to \eqref{eq:split117f} and a nontrivial
action on the cube root. Its conjugates have the same
properties. Search gives each \(q_l\). Separate primes
are needed because other ground fields might already
contain the missing root.

Choose one further prime \(q_*>13\), distinct from the
others, prime to \(3Ha_i\) and split in the same binomial
splitting field. We will impose at all these primes
\begin{equation}\label{eq:eisen117f}
                       q\Vert T^3+a_i.
\end{equation}
In the chosen expression for \(T\), first set all
coordinates except \(X_1=w\) to zero. Then \(T=w^H\).
The binomial has a simple root at each prime, so choose
a lift modulo \(q^2\) with valuation exactly one. These
congruences remain valid if all other coordinates are
multiples of the product of the \(q^2\).

For the \(d\)-th distinct output served at label \(i\),
require the positive integral tuple \(X\) to avoid the
first \(d\) nonzero integer polynomials in \(m_i-1\)
variables in a fixed enumeration. Choose the other
coordinates in the indicated progressions so that none
of the polynomials becomes identically zero in \(w\).
This is possible by Zariski density of the grid. Now
\(T=T(w)\) is a fixed nonconstant integer polynomial.
Put \(\delta(w)=T(w)^3+a_i\). The polynomial
\(4\delta(w)^2-27\) is squarefree. In fact every finite
critical value of \(T(w)\) is an integer: it is a
composition of maps \(v\mapsto v^5+c\) with integral
constants, or a translated square, or the identity.
The extra third power contributes only the critical
value \(a_i\) to \(\delta\), besides the images of the
earlier critical values. None is \(\pm\sqrt{27}/2\).

\subsection{Testing candidates without a bound for the exceptional fields}

Before trying a candidate, prepare a finite list of
tests at the current layer. For every \(l\le n\) put
\(B_l=E_l L_{n-1}\). Include the test for \(C_{a_l}\)
over \(B_l\). For the first formula we also maintain a
finite list of curves \(V_{a_l,h}\) over \(B_l\), to
preserve all previously computed lifts. The list is
initially empty. The rule for adding curves to it is
given below. For the square-sum formula retain a bound
for the heights of possible coordinates above all
previously obtained values of \(T\), initially one.

Choose a prime \(r_n>2^{120n}\), unramified in
\(M_{n-1}\prod_{l\le n}E_l^c\), avoiding the label
primes and all current congruence primes, with a simple
root of \(4\delta(w)^2-27\) modulo \(r_n\).
Here the product denotes compositum. We may demand
\(r_n>2^{30}B^{60}\) for the largest of the retained
multiplicative height bounds \(B\). The prime-divisor
argument of Section~\ref{sec:cubic116} supplies such
primes after discarding the finite set of bad reductions.
Choose a lift at which \(r_n\Vert4\delta(w)^2-27\).
The Chinese remainder theorem allows all conditions
including \eqref{eq:eisen117f}, with \(w\) positive and
arbitrarily large outside the finitely many forbidden
zeros.

Let \(\alpha\) be the largest real root of
\[
               Z^3-(Z+1)(2Z+1)\delta(w).
\]
This cubic is Eisenstein at \(q_*\) and its discriminant
\(\delta(w)^2(4\delta(w)^2-27)\) is positive and has
order one at \(r_n\). Its splitting field \(S\) therefore
has group \(S_3\), is totally real, and is disjoint from
the preceding normal compositum including the active
ground fields. Inertia at \(r_n\) is a transposition.
In particular \(B_l(\alpha)/B_l\) is cubic for every
\(l\le n\).

Reject the candidate if any of the following occurs.
\begin{enumerate}
\item For some \(l\le n\) a new integral point of
\(C_{a_l}\) over \(B_l(\alpha)\) has \(T\notin B_l\).
\item A retained \(V_{a_l,h}\) gains an integral point
over \(B_l(\alpha)\).
\end{enumerate}
Here all tests compare actual finite lists by
Lemma~\ref{lem:curves117f}, with the old and new rings
of integers in the specified embeddings. Upon rejection
repeat with a strictly larger eligible \(r_n\), requiring
it to be unramified also in the splitting fields of all
rejected candidates at this stage. For every \(l\) the
cubic extensions tried over \(B_l\) are pairwise distinct:
the current transposition acts nontrivially on the three
embeddings and gives ramification above the new prime,
where all the rejected fields were unramified. The base
fields and the finite test list have not changed during
these trials. By Lemma~\ref{lem:curves117f} each test can
reject only finitely many of them. This proves termination
without computing the exceptional sets.
Upon acceptance put \(L_n=L_{n-1}(\alpha)\),
\(M_n=M_{n-1}S\), and write \(\alpha_n=\alpha\).

For \(l\ne i\) no new integral point of \(C_{a_l}\)
can occur. Otherwise \(T\in B_l\) by the test, and \(Z\)
generates \(B_l(\alpha)\). At \(q_l\) the base \(B_l\)
splits completely and the extension is totally ramified
by \eqref{eq:eisen117f}. Put \(d=T^3+a_l\).
A cubic of the displayed form can give this local degree
only if \(d\) vanishes modulo the place. Indeed if \(d\)
is a unit, a nonzero discriminant modulo the place gives
unramified roots, and a zero discriminant gives a simple
and a double root. A triple root for a unit would require
both \(4d^2=27\) and \(4d^2+9d=0\), impossible in
characteristic greater than \(13\). A simple root lifts,
precluding irreducibility over the completion.
But \(T^3=-a_l\) has no solution in \(\mathbb F_{q_l}\).
For \(l=i\) at least the prescribed point is new, and
the entire finite list of new points can be computed.
This argument also applies after any number of earlier
requests for \(i\). The only tests on the active curve
itself exclude new values of \(T\) outside the old field.

\subsection{Preserving the lifts and recovering the minimal fields}

For every new point of \(C_{a_i}\) over
\(B_i(\alpha)\), recover all lifts in that ring of
integers. In the first formula solve successively
\(V_{a_i,h}\) with right hand side first \(T\), then
the first coordinate from the previous step, through
the required finite number of steps. For each nonzero
right hand side retain this curve for all future tests,
even if the list of points is empty. If a right hand
side is zero the only solution is the zero pair over
the entire final field \(E_iL\). Indeed \(X^5+a_i\)
is Eisenstein at every prime of \(E_i\) over \(a_i\),
whereas all finite stages inside \(E_i M\) have degree
over \(E_i\) dividing a power of six, where
\(M=\bigcup_n M_n\). No fifth-degree field can occur.
Thus the recursion is finite and effective. Future tests
preserve every one of its lists. In the square-sum case
the existing lifts can be listed by the house bound
\[
             |\sigma X_j|^2\le \sigma T
\]
at every embedding, since \(E_iL\) is totally real.
Retain a rational bound exceeding one and all square
roots of the absolute values of these conjugates of
\(T\), including when no lift exists yet. At any later
extension stage \(s\), \eqref{eq:height116} applied over
\(E_iM_{s-1}\) excludes new coordinates of such bounded
height outside \(E_iM_{s-1}\). Furthermore
\[
     E_iL_s\cap E_iM_{s-1}=E_iL_{s-1}
\]
by the degree-three extension and disjointness of the
new splitting field. Thus these finite lift lists also
remain fixed. Only finitely many curves and bounds are
added at each step. An idle stage changes none of them.

\begin{proof}[Proof of Theorem~\ref{th:field117}]
Take \(L=\bigcup_n L_n\). The disjointness and height
proof in Section~\ref{sec:cubic116}, based on
\eqref{eq:height116}, gives the asserted field algorithms.
Indeed beyond a computable index depending on \(E\), every
new \(r_n\) is unramified in \(E M_{n-1}\), by its size
and the discriminant of \(E\). The same argument works
with idle stages because these add no elements.

Fix a label \(i\). The curve \(C_{a_i}\) had no points
over the initial ring of integers at assignment. At each
later stage, including the extension step of its own
assignment stage, it gains integral points only if an
output for \(i\) is being served. Every such request
produces one prescribed lift. The tests and height bounds
show that no additional lift of an old projected point
can occur later. Every point in the union occurs at a
finite stage. Thus the required finite sets in (i) are
exactly the newly computed lifts at the respective stages.
Given a genuine output, one finds the stage by simulation.

Suppose a projected point first appears at a stage \(s\)
serving \(i\). Its field over \(E_i\) is a subfield of
\(E_iL_s\) not contained in \(E_iL_{s-1}\). It contains
\(E_i(\alpha_s)\). To see this, in the Galois group of
\(E_iM_s/E_i\) the last \(S_3\) is a direct factor.
The fixing subgroup of the point field contains the
individual point stabiliser of order two in this factor.
If the projection to the last factor exceeds that
stabiliser, conjugation gives a second transposition
supported on the last factor alone, so the subgroup
contains the whole factor. This would put the point in
\(E_iM_{s-1}\), hence in \(E_iL_{s-1}\), a contradiction.
The projection therefore fixes \(\alpha_s\).
Every lift contains the field of its projection, while
the prescribed lift already lies over \(E_i(\alpha_s)\).
This gives exactly the claimed minimal fields, with
linearly disjoint closures by the private primes.

Write \(T\) for either chosen polynomial in the affine
coordinates \(X\). It has no critical point with nonzero
critical value. For the nested formula this follows
inductively by differentiating the last step, and for
a sum of squares it is immediate. Thus any possible
singular point of the hypersurface would have \(T=0\)
by smoothness of the binary curve, where the cubic in
\(Z\) has nonzero discriminant. The hypersurface is
geometrically integral by Eisenstein in \(Z\) at a
simple factor of \(T^3+a_i\). Such a factor exists since
specialising the other variables to zero gives
\(X_1^{3H}+a_i\), with only simple roots. Monicity
gives a finite projection to the affine \(X\)-space.
The avoidance rule makes every infinite subset of
the prescribed projections dense, first over \(\Q\)
and therefore over its algebraic closure by expansion
of coefficients in a rational basis. A proper closed
subset of the geometrically integral hypersurface has
smaller dimension, so cannot map onto a dense subset.
The degrees follow from the displayed formulas.
\end{proof}

\begin{corollary}\label{cor:count117f}
For each of the fixed rings and arities in
Theorem~\ref{th:field117}, infinitude of the integral
point set is \(\Pi^0_2\)-complete and finiteness is
\(\Sigma^0_2\)-complete. For any fixed positive integer
\(b\), deciding whether there are at least \(b\) integral
points is undecidable even on these instances with a finite
point set and at most \(b\) minimal fields.
\end{corollary}
\begin{proof}
The ring is computable. Thus one can enumerate the points
without repetitions, and infinitude asserts that every
positive integer bound on the count is attained or exceeded
at a finite stage. For hardness, given a computable predicate
\(R(e,i,s)\), print \(k\) as soon as every \(i\le k\)
has some \(s\) with \(R(e,i,s)\). There are infinitely many
distinct outputs exactly when
\(\forall i\,\exists s\,R(e,i,s)\). Apply the theorem,
and complement for finiteness. For the last assertion
print \(b\) distinct symbols if a specified computation
halts, and no symbols otherwise.
\end{proof}

\paragraph{A check of two successive local choices.}
For active prime \(17\), other prime \(19\) and \(H=2\),
one can take
\[
                (w,q,r)=(24,163,59),\qquad(357,1777,3851).
\]
With \(\delta=w^6+17\) each \(q\) divides \(\delta\)
exactly once and each \(r\) divides \(4\delta^2-27\)
exactly once. The second \(q\) splits the first cubic.
At that prime three residues of \(T\) give a repeated
root on the other curve, each with a separate simple
root as required. These finite examples use the same
Eisenstein prime for both purposes and check only the
local conditions, not the height bounds or the tests
on the integral points.

\section[Real and local conditions]{Real bounds and local integral points}
In this section \(h\) is the minimum absolute value of a
coordinate and \(W\) the maximum absolute difference of two
coordinates. A polynomial is quadratic along the diagonal
if it has degree two in \(y\) after \(x_n=y,\ x_i=y+w_i\)
for \(i<n\).
\begin{theorem}\label{th:double117}
For \(n\ge2\), consider a single integer polynomial of variable
degree \(D\ge3\) in \(n\) variables with the following restrictions.
\begin{enumerate}
\item The affine hypersurface is smooth and geometrically integral.
Its equation has degree two along the diagonal.
\item Every real point has positive coordinates with \(h\ge2\)
and \(W^D\le h\).
\item There is an explicit rational point and, for every prime
\(p\), a \(\Z_p\)-point smooth modulo \(p\).
\end{enumerate}
For any given nonzero polynomial \(P\) of degree at most \(d\ge1\) in
\(n-1\) variables, one can construct a lift in this class of degree \(2d+2\).
Projection to the differences gives a bijection of zero sets
over the rings of integers of all totally real algebraic
extensions of \(\Q\), simultaneously. For a fixed family
\(P(e,\mathbf w)\) with no identically zero specialisation
on the integer input domain, the lift can be chosen polynomial
in the input with this same degree in the unknowns.
\end{theorem}
\begin{proof}
Let \(r=n-1\), fix \(P\ne0\), and put
\[
 \begin{aligned}
 a&=2P(\mathbf0),& b&=1+a^2,& t&=1+2a^2b^2,\\
 A&=a^2+b^2,& M&=t^2A^2,& R(\mathbf w)&=2bP(\mathbf w).
 \end{aligned}
\]
Thus \(R(\mathbf0)=ab\) and \(\gcd(M,ab)=1\), including
the case \(a=0\), when \(M=1\). Define
\[
  \gamma=1-2(\partial_1R)(\mathbf0)t^4 A^2a^2,\qquad
  Q=\sum_{i=1}^r w_i^2,\qquad D=2d+2 .
\]
Take \(L\) to be one plus the sum of squares of the
coefficients of \(\gamma R\), so \(L\) bounds the sum of
their absolute values. Put
\[
             C=M+2^D+3+(L+1)(2+2L)^D .
\]
Use \(w_i=x_i-x_n\) and \(Y=x_n-2\). With nonnegative
integer parameters \(c_i\) to be chosen below, take
\begin{equation}\label{eq:double117}
 F=R^2Y^2-MY+
   M\left(t^2+CQ^{d+1}+\sum_{i=1}^r c_iw_i^2\right)
   +R\gamma w_1=0 .
\end{equation}
The \(Y\)-independent term \(MCQ^{d+1}\) gives the exact
degree \(D\), preserved by the invertible affine change.

\paragraph{The fibre over the origin.}
When \(a\ne0\) the two roots at \(\mathbf w=\mathbf0\) are
\[
                     \frac{t^2A}{a^2},\qquad
                     \frac{t^2A}{b^2}.
\]
Both denominators are reduced and greater than one, and
they are relatively prime. Thus this fibre gives no algebraic
integer zero but supplies a rational point integral at each
given prime, with the choice of point allowed to depend on the
prime. When \(a=0\) the unique root is \(Y=1\).

To check smooth reduction, if \(p\mid ab\) the derivative
\(F_Y\) at an integral root is \(-M\bmod p\), a unit.
Otherwise the two roots are \(p\)-integral. They are simple
modulo \(p\) unless
\[
                    p\mid Mt^2(a^2-b^2)^2 ,
\]
by the discriminant. If \(p\mid M\), the roots reduce to
zero and \(\gamma\equiv1\bmod p\). If \(p\mid b^2-a^2\),
then \(p\mid a^4+a^2+1\), hence \(a^6\equiv1\bmod p\).
At the common root we have
\(Y^2\equiv t^4A^2a^2\bmod p\). In either case
\[
   F_{w_1}(\mathbf0,Y)
    =ab\big(2(\partial_1R)(\mathbf0)Y^2+\gamma\big)
    \equiv ab\not\equiv0\pmod p .
\]
The change back to \(\mathbf x\) is unimodular, so the same
smoothness conclusion holds there.

\paragraph{The real locus and the integral projection.}
Write \(\rho=\sqrt Q\) and \(F_0=F(\mathbf w,0)\).
For \(\rho\le (2+2L)^{-1}\) the absolute value of
\(R\gamma w_1\) is at most \(L\rho\le1/2\).
For larger \(\rho\) it is bounded by
\(L(2+2L)^D\rho^D\), using the coefficient bound when
\(\rho\le1\) and the degree bound \(d+1\) when \(\rho>1\).
Consequently
\[
             F_0/M\ \ge\ \tfrac12+(M+2^D+3)\rho^D .
\]
Every real root satisfies \(Y\ge F_0/M\). Each coordinate
is at least \(Y+2-\rho\). For \(\rho\le1/2\) this is at
least two and \(W\le1\). For \(1/2<\rho\le1\) use
\((2\rho)^D>1\), and for \(\rho>1\) use \(\rho^D\ge\rho\).
Both ranges give a lower bound of at least two and at least
\((2\rho)^D\ge W^D\).

Let the coordinates be algebraic integers in a totally
real extension. Suppose \(w_j\ne0\) for some \(j\) and
\(R\ne0\). At every embedding of the finite field generated
by the coordinates we have \(R^2Y<M\) by \(F_0>0\), and
\(Y>M\rho^D\). Hence
\[
                       |R w_j^{d+1}|<1 .
\]
The nonzero algebraic integer on the left would have
absolute norm less than one. Thus \(R=0\), and the unique
root is \(Y=t^2+CQ^{d+1}+\sum_i c_iw_i^2\). Together with
the origin calculation this proves the asserted bijection.

\paragraph{Smoothness and uniform choice.}
Put \(\Delta=M^2-4R^2F_0\). Its zero set misses
\(R=0\) and the origin, since \(a^2\ne b^2\).
At any point of the universal hypersurface \(\Delta=0\)
in \((\mathbf w,\mathbf c)\)-space some
\(\partial\Delta/\partial c_i=-4MR^2w_i^2\) is nonzero.
Thus the universal hypersurface is smooth. Generic smoothness
in characteristic zero for its projection to parameter space
gives a nonempty open set of parameters on which the zero
set of \(\Delta\) is smooth. Indeed no irreducible component
of the critical locus can dominate the parameter space.
Otherwise the parameter coordinates would have independent
differentials at a general smooth point of that component
by separability. The differential on the ambient smooth
hypersurface would then also be surjective, a contradiction.

For such parameters the equation on \(R\ne0\) is smooth
by completing the square,
\((2R^2Y-M)^2=\Delta\). On \(R=0\) use \(F_Y=-M\).
The discriminant is nonconstant because \(F_0\) has degree
\(D\). Its smooth zero set over the algebraic closure implies
that it is not a square in the geometric rational function
field. Primitivity in \(Y\), using the nonzero constant
coefficient of \(Y\), proves geometric integrality.

For fixed input the good parameters can be found by
enumerating nonnegative integer tuples and testing the
Jacobian ideal over \(\Q\). For a family work first over
\(\Q(e)\), taking \(d\ge1\) to bound the generic degree
in the differences. All coefficients above, including
\(L\) and \(C\), are polynomial in \(e\). An ideal identity
over \(\Q(e,\mathbf c)\) for \(\Delta\) and its first
derivatives in \(\mathbf w\), after clearing denominators,
gives a nonzero polynomial \(U(e,\mathbf c)\in\Z[e,\mathbf c]\)
which vanishes at every bad specialisation. There are only
finitely many integer inputs at which \(U(e,\cdot)\) vanishes
identically. For each such integer with \(P(e,\cdot)\ne0\)
repeat the calculation at that input to obtain a nonzero
polynomial in \(\mathbf c\) alone. Take an integer \(B\ge2\)
larger than each individual parameter degree in this finite
list and in \(U\). Substitution \(c_i=z^{B^{i-1}}\) keeps
distinct monomials in \(\mathbf c\) distinct, so it introduces
no new exceptional inputs. Take \(z(e)\) to be two plus the
sum of squares of all coefficients in \(z\) of all the
resulting polynomials, including the generic one. The
univariate root bound places this integer above the absolute
values of all roots of every nonzero specialised polynomial
on the list. This gives the desired uniform choice.

\end{proof}

The degree \(2d+2\) is sharp for the specified projection
when \(r\ge2\). Take \(P=w_2-w_1^d\), whose integer zeros
remain Zariski dense on its hypersurface after removing
any bounded set.
Write a putative lift of degree \(D\ge3\) as
\(A_2(\mathbf w)Y^2+A_1(\mathbf w)Y+A_0(\mathbf w)\)
with \(Y=x_n-2\) and \(A_2\not\equiv0\).
At a large integral zero of \(P\), if \(A_2\ne0\), both
roots are real and each is at least \(W^D-2\).
Their product is \(O((1+W)^D)\) since \(|A_2|\ge1\).
Thus \(A_2=0\) on all sufficiently large integral zeros
of \(P\), so \(P\mid A_2\). At these points \(A_1\ne0\),
since an entire real line is forbidden. If \(P^2\nmid A_2\),
choose such a point with \(A_2/P\ne0\). Varying \(w_2\)
across it changes the sign of \(A_2\), while \(A_1\)
keeps its sign and the discriminant stays positive. The
sum of the two roots tends to minus infinity on one side.
This contradicts positivity, proving \(P^2\mid A_2\)
and \(D\ge2d+2\). This argument requires the given
difference projection and does not bound arbitrary reductions.

\subsection{Critical width over rings of totally real numbers}
\label{sec:local117f}

Let \(K\) be any totally real algebraic extension of \(\Q\).
Let \(\mathcal S\) be a set of rational primes such that in
every finite subfield of \(K\) the residue fields at all
primes above \(\mathcal S\) have \(-1\) nonsquare.
In particular \(2,5,13\notin\mathcal S\).
For every ring
\[
             \mathcal O_K\subseteq A\subseteq
                        \mathcal O_K[\mathcal S^{-1}]
\]
the following transformation preserves the full point set
by a polynomial bijection.

\begin{proposition}\label{prop:local117f}
Let \(P\in\Z[w_1,\ldots,w_{n-1}]\) be nonzero of degree \(d\),
with \(n\ge2\). For \(D=4s\ge2d+6\), one can effectively
construct a smooth geometrically integral hypersurface of
degree \(D\) in \(n\) variables satisfying the real and
local conditions of Theorem~\ref{th:double117}. Its points
over every \(A\) above correspond bijectively to the zeros
of \(P\) over \(A\).
\end{proposition}
\begin{proof}
In the coordinates \(x_n=y,\ x_i=y+w_i\) put
\[
 R=P(5w_1-1)(13w_1-1),\qquad T=100+16\sum_i w_i^2,\qquad
 F=R^2y^2-y+C^2 T^{2s}.
\]
Here \(C\) is a positive integer. The degree is \(D\),
also in the equality case since the terms of top degree
then have different degrees in \(y\). The two levels
\(\pm 1/(2C)\) of \(RT^s\) can be made regular by taking
\(C\) sufficiently large. The differential vanishes on the
critical locus, giving only finitely many critical values
in characteristic zero. One can test regularity by ideal
membership. The discriminant \(1-4C^2R^2T^{2s}\) therefore
has simple zeros and is nonconstant. Completing the square
where \(R\ne0\) and using \(F_y=-1\) where \(R=0\) proves
smoothness. Primitivity and the nonsquare discriminant
give geometric integrality.

On real points \(y\ge T^{2s}\), so \(h\ge T^{2s}/2\ge2\)
and \(W\le2\max_i|w_i|\le h^{1/D}\), with all coordinates
positive. Taking \(w_1=1/5\) or \(1/13\), the remaining
differences zero and \(y=C^2T^{2s}\), gives rational
points. At least one is integral at each prime, with
derivative \(-1\) in \(y\).

At an \(A\)-point, work in a finite subfield containing
all coordinates. Write \(G=CRT^s\). We have
\[
                      (2R^2y-1)^2=1-4G^2.
\]
A pole of \(G\) must lie above \(\mathcal S\). At that
place division by \(4G^2\) gives a unit square with
residue \(-1\), a contradiction. Hence \(G\) is integral.
At every real embedding \(|G|\le1/2\), so its norm forces
\(G=0\). The two rational roots of the auxiliary factors
are excluded from \(A\) and \(T>0\). Thus \(P=0\) and
\(y=C^2T^{2s}\), proving both recovery and uniqueness.
\end{proof}

\begin{corollary}\label{cor:width117f}
Let \(L\) be the field of Theorem~\ref{th:field117}.
Over the ring of integers of every totally real finite
extension of \(L\), existence of a point remains undecidable
on the class of Theorem~\ref{th:double117}, already with
three variables of total degree twelve or four variables
of total degree eighteen. In each case one may promise
that the set of integral points is finite. The equation
can be chosen polynomial in the prime parameter.
\end{corollary}
\begin{proof}
Write the extension as \(K=EL\) with \(E\) totally real.
Take respectively the binary family \(G_a(X_1,Z)\) of
degree five and the ternary family
\(G_a(X_1^2+X_2^2,Z)\) of degree eight from
Theorem~\ref{th:field117}. Both are monic in \(Z\),
so no specialisation is the zero polynomial.
The simultaneous integral bijection of
Theorem~\ref{th:double117} gives the asserted degrees
\(2\cdot5+2\) and \(2\cdot8+2\) and preserves finiteness.
Apply the program that prints once on halting and never
otherwise. The conclusion concerns these infinite
extensions, leaving the corresponding problems over
\(\Z\) open.
\end{proof}

\subsection{Avoiding a proposed negative test and every short witness}
\label{sec:escape117}

A negative test is a procedure which may run forever, but
may report failure only on a negative input. Consider also
a terminating test for a sufficient condition for a positive
answer, for instance a search through a finite height range.
The following observation makes the two tests fail on the
same computable sequence. We include the recursion argument
to specify the uniformity in the tests.

\begin{proposition}\label{prop:avoid117}
Let \(r\) be a total computable reduction from halting on
empty input to a decision problem on natural numbers,
possibly with a promise. Its whole range must satisfy the
promise. Let \(N\) be a computably enumerable set of negative
instances and \(B\) a decidable set of affirmative instances,
with soundness required only on the range of \(r\).
For any total computable function \(g\) there is an effective
strictly increasing reduction \(a(e)>g(e)\) from the same
halting problem with
\[
          a(e)\in\operatorname{range}(r)\setminus(N\cup B).
\]
All algorithms are uniform given the indicated programs.
\end{proposition}
\begin{proof}
Given \(e\) and a bound \(b\ge0\), construct \(b+2\)
programs knowing their own list of indices \(j_i\).
For clarity, let \(s(x,i)\) be a computable index for a
zero-input program which runs binary program \(x\) on
\((x,i)\), obtained by inserting these constants in a
wrapper. Write a binary program with arguments \(x,i\)
using the list \(s(x,0),\ldots,s(x,b+1)\) in the rules
below. If \(c\) is its index, take \(j_i=s(c,i)\).
This gives precisely the required list, without executing
any program during its construction.

Each program first computes all \(r(j_i)\). If two agree,
use the first colliding pair in lexicographic order, halt
the first member and let all other members run forever.
This contradicts the reduction, so the values are distinct.
Otherwise member \(i\) runs forever if \(r(j_i)\in B\).
In the remaining case it halts just when either \(e\)
halts or \(r(j_i)\) enters \(N\), testing these in parallel.
The first rule excludes membership in \(B\) by soundness.
The second excludes membership in \(N\) for the same reason.
Thus every member halts exactly when \(e\) does. At least
one of the distinct nonnegative values exceeds \(b\).
Select the largest. Recursively take \(b\) to be the maximum
of \(g(e)\), zero and the previously selected value, omitting
the last at the first step.
\end{proof}

\begin{corollary}\label{cor:escape117}
Fix one ring and one family of Theorem~\ref{th:field117}
or Corollary~\ref{cor:width117f}. Prescribe a total computable
height bound \(H(a)\ge1\) with integer values and any one
sound negative test, including a uniform enumeration of
such tests run in parallel. There is a strictly increasing
computable sequence of prime parameters on which existence
is still undecidable, every solution set is finite, the
negative test never succeeds, and every solution has some
coordinate of absolute multiplicative Weil height greater
than \(H(a)\).
\end{corollary}
\begin{proof}
Use the prime selected for a program printing exactly
one symbol if the given machine halts and none otherwise.
Effective Northcott and decidable integrality give a
terminating positive test for a tuple with all heights
at most \(H(a)\), by enumerating a finite list and checking
the equation. For the lifted family test the actual lifted
coordinates. The polynomial lifts may be fixed on all prime
parameters, since the original equation is monic in \(Z\).
Apply Proposition~\ref{prop:avoid117}. The sequence depends
on the tests. No single sequence is asserted to work
against all possible negative tests simultaneously.
\end{proof}

\paragraph{Comparison with a sieve on a curve.}
The question about negative tests is also suggested by
Appendix~C of the project note \emph{Moving quadratic
extensions and a family of plane quartics}
(\path{H10_moving_quartic.tex}, 24 December 2026).
We record the exact conditional implication without using
any computation of a group of rational points. Suppose a
family has closed sets \(Z_e\subset\widehat{\Z}\) given
by uniformly enumerable forbidden residue classes, and
solubility is equivalent to \(Z_e\cap\Z\ne\varnothing\).
The inputs with \(Z_e=\varnothing\) are computably enumerable.
Indeed compactness gives a finite covering by forbidden
classes, and a proposed covering is checked modulo the
least common multiple. If halting reduces to solubility,
Proposition~\ref{prop:avoid117} with \(B=\varnothing\)
gives an increasing reduction on which every \(Z_e\)
is nonempty. The set of inputs with \(Z_e\ne\varnothing\)
but no ordinary integer index is then hard for complements
of computably enumerable sets. It is complete for that
class if affirmative inputs are enumerable. This implication
uses the stronger reduction hypothesis. It supplies no such
reduction for that family of quartics.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}